\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[margin=1in,headheight=15pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage{microtype,booktabs,enumitem,array,fancyhdr,xcolor,caption,tikz}
\definecolor{ink}{RGB}{20,47,65}
\definecolor{link}{RGB}{12,85,103}
\definecolor{greenink}{RGB}{0,101,89}
\definecolor{soft}{RGB}{226,241,238}
\definecolor{ruler}{RGB}{156,181,183}
\usepackage[colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
 pdfauthor={Scott Hicks},
 pdftitle={Minimum diameters of Hilbert cubes under prime residue restrictions},
 pdfsubject={Computational number theory. Preprint with AI-generated mathematics and text.},
 pdfkeywords={Hilbert cube, admissible tuple, distinct subset sums, primes, additive combinatorics},
 bookmarksnumbered=true]{hyperref}
\input{glyphtounicode}
\title{Minimum diameters of Hilbert cubes under prime residue restrictions}
\author{Scott Hicks}
\date{16 December 2026}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\sums}{\Sigma}

\newcommand{\FinalPrime}{43}
\newcommand{\LastAxes}{(780, 1092, 1530, 2090, 2772, 3828, 6510, 11970)}
\newcommand{\LastSpan}{30\,572}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Minimum diameters of Hilbert cubes\\[3pt]
under prime residue restrictions\par}
\vspace{7pt}
{\large Scott Hicks\par}
\vspace{4pt}
{\small\color{link}Computational preprint \enspace$\cdot$\enspace 16 December 2026}
\end{center}
\begin{abstract}
How short an interval can contain the $256$ distinct subset sums of
eight positive integers if they must miss a residue class modulo
every prime? Two exhaustive searches give a lower bound of $32\,002$
on the diameter, improving a reported bound of $20\,002$.
Every candidate of diameter at most $32\,000$ fails a test at a prime
at most $43$. This cutoff is sharp, although the test at $41$ can be
omitted. A separate calculation gives the same lower bound for cubes
consisting entirely of primes. In arbitrary dimension we determine
the exact minima and all minimizers for tests through $7$ and through
$11$ in their respective ranges $d\ge5$ and $d\ge8$. We also determine the limiting diameter
per vertex for every fixed cutoff below $19$. The joint limit for
$7$ and $13$ alone is seven eighths of the product of their individual
limits.
\end{abstract}
\begin{center}\small
\end{center}

\section{The Diameter Problem}\label{sec:start}
Choose any subset of the three steps $2$, $12$, and $18$ and add
its members. Each step can be taken or skipped, giving eight choices.
They give eight different sums. Adding $663\,569$ to each of them
produces eight primes, as in Szymkowiak's example~\cite{record}.
The first and last are $663\,569$ and $663\,601$. Their difference,
$32$, is the \emph{diameter} of the cube.

\begin{center}
\begin{minipage}[c]{.39\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\coordinate (a) at (0,0); \coordinate (b) at (2.05,0);
\coordinate (c) at (0,1.48); \coordinate (d) at (2.05,1.48);
\coordinate (e) at (.95,.78); \coordinate (f) at (3,.78);
\coordinate (g) at (.95,2.26); \coordinate (h) at (3,2.26);
\draw[link!65,line width=.7pt] (a)--(b)--(d)--(c)--cycle
(e)--(f)--(h)--(g)--cycle (a)--(e) (b)--(f) (c)--(g) (d)--(h);
\foreach \pt/\val in {a/0,b/2,c/12,d/14,e/18,f/20,g/30,h/32}
  \node[draw=greenink!65,fill=white,rounded corners=3pt,
        text=ink,inner sep=2.6pt] at (\pt) {$\val$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.575\linewidth}\small
\textit{Figure 1.} Each direction adds one step. The labels show
offsets before translation. For example, the two steps $12$ and $18$
lead to $30$, and the last step of $2$ gives $32$.\\[6pt]
With eight steps there are $2^8=256$ choices.
Requiring every choice to give a different integer is a constraint
even before testing primes.
\end{minipage}
\end{center}

The reason for looking at residues is already visible in this
example. Modulo $5$ the eight offsets occupy $0,2,3,4$ and miss $1$.
A translation by $4$ modulo $5$ therefore avoids multiples of $5$.
If the offsets filled all five classes, every translation would
contain a multiple of $5$. Once the smallest vertex exceeds $5$,
that multiple would rule out a cube of primes.

This leads to two distinct questions. How tightly can the offsets
be packed while leaving a gap at every prime? How tightly can they
be packed if a single translation must make every vertex prime?
For the first question only finitely many primes need to be checked
in each dimension. The second also requires a choice of translation.
\vfill
\noindent\textcolor{ruler}{\rule{\linewidth}{.5pt}}\\[-2pt]
{\footnotesize\noindent
\textit{Provenance.} Scott Hicks initiated and directed the investigation.
OpenAI's Codex (GPT-6) generated the mathematics, computations, and text.
The results have not undergone independent human verification or peer review.
See Section~\ref{sec:outlook}.\par}
\newpage
\subsection{Definitions and the Main Bound}
Given positive integers $a=(a_1,\ldots,a_d)$, write
\[
 \sums(a)=\left\{\sum_{i\in I}a_i:I\subseteq\{1,\ldots,d\}\right\},
 \qquad D=\sum_{i=1}^d a_i.
\]
A translate $m+\sums(a)$ is a \emph{Hilbert cube} with axes $a_i$.
It is \emph{proper} if its $2^d$ sums are distinct. Its diameter is $D$.
We identify axis lists up to permutation. A cube is \emph{admissible}
if it omits at least one residue class modulo each prime.
A cube fails the test at $p$ if it represents every class modulo $p$.
These properties are invariant under
translation.

For $y\ge2$ let $D_d(y)$ denote the minimum diameter of a proper
cube passing the tests at all primes $p\le y$. Equivalently,
some translate consists of integers coprime to
$W_y=\prod_{p\le y}p$, by the Chinese remainder theorem.
Binary multiples of $W_y$ show that this minimum exists.
More than $2^d$ residues cannot occur, so the fully admissible
minimum is $A_d=D_d(2^d)$.

Szymkowiak's sequence A398220~\cite{oeis} begins
$2,8,32,82,302,1238,7792$. His report of 3 November 2026~\cite{record}
gives $20\,002\le A_8\le116\,306$. We use that dated comparison
throughout.

\begin{theorem}\label{thm:main}
Every proper eight-dimensional Hilbert cube of diameter at most
$32\,000$ represents all classes modulo some prime at most $43$.
The test at $41$ may be omitted, but no smaller prime cutoff suffices.
In particular,
\[
 \boxed{\quad32\,002\le A_8\le116\,306.\quad}
\]
Every proper eight-dimensional Hilbert cube consisting entirely of
primes also has diameter at least $32\,002$.
\end{theorem}

The upper example is admissible. The existence of a translate of it
consisting entirely of primes remains open. The prime tuples
conjecture would supply infinitely many such translates~\cite{polymath}.
No proof here assumes that conjecture.

\subsection{Related Work and Organization}
Polymath~\cite{polymath} studies narrow admissible tuples without
the cube constraint. Nguyen and Vu~\cite{nv} study incomplete
sumsets modulo a prime. Croot, Mao, and Yip~\cite[Theorem 1.5 and
Corollary 2.14]{cmy} prove, in particular, that distinct axes in
$[1,N]$ generating a cube of primes have dimension
$O(\log N/\log\log N)$. Here the main finite question fixes the
dimension and minimizes the span.

Section~\ref{sec:computation} proves Theorem~\ref{thm:main}.
Sections~\ref{sec:binary}--\ref{sec:eleven} fix a short list of primes
and give exact formulas in growing dimension.
Sections~\ref{sec:growth} and~\ref{sec:joint} study the limiting
diameter per vertex, including a strict improvement from combining
the tests at $7$ and $13$.

\section{The Exhaustive Search in Dimension Eight}\label{sec:computation}

Two elementary observations restrict both searches. Every axis
must be even, since the empty sum already gives zero modulo $2$.
At most one axis can be nonzero modulo $3$. Indeed, two nonzero
residues are equal or opposite, and in either case their four subset
sums give all three residues.

The first search tests full admissibility. The second lists every proper
cube passing the tests through $31$, then checks which larger primes
exclude it. Both searches use the same inclusive diameter limit
$32\,000$ but different intermediate states.

\subsection{Increasing Axes and Feasible Translations}
Divide all axes by two, which preserves every odd-prime test. At
a prefix with set of sums $H$ store
\[
 R_p=\{t\in\Z/p\Z:0\notin t+H\}.
\]
Initially $R_p$ contains all nonzero residues. Adjoining $x$ replaces
$R_p$ by $R_p\cap(R_p-x)$, since the new cube is $H\cup(x+H)$.
Empty sets can be discarded permanently. If $R_p$ is a singleton,
every further axis must be divisible by $p$. The first program
uses these tests for odd primes up to $61$. At depth five it can defer
primes above $31$ since only $32$ sums are present. The deferred masks
are recovered from the four-axis state at depth six. When there are $r$
axes still to place, remaining budget $L$, and next axis $x$,
we require
\begin{equation}\label{eq:tri}
 rx+\binom r2\le L,
\end{equation}
since the axes are strictly increasing. At a full list, sort the
integer subset sums, discard any repetition and check the remaining
primes through $251$ directly.

At diameter $32\,000$ the program found no admissible proper list. Its counts
at lengths two, three and four were $1\,268\,444$, $276\,904\,838$
and $17\,743\,720\,937$, respectively. A separate calculation of the
corresponding residue and budget conditions reproduces these values.
The optimized search uses tables of allowed residues through $19$.
Those tables were checked by direct evaluation. The supplementary
material preserves the original optimized implementation, its log,
and a version adding explicit checks on intermediate updates.

\subsection{Seven Multiples of Six and One Insertion}\label{sec:second}
In dimension $d$, the second program takes $d-1$ axes $6b_i$ first. The reserved axis
$2e$ is the unique nonmultiple of $6$, if present, and otherwise the
largest axis. For a diameter limit $D$ we have
\[
 b_1<\cdots<b_{d-1},\qquad
 \sum b_i\le \left\lfloor\frac{D-2}{6}\right\rfloor.
\]
Enumerate the positive $b_i$ subject to \eqref{eq:tri} in these units.
For a prefix $b_1,\ldots,b_j$ and each prime $5\le p\le y$, the
second program tracks the residues of \emph{signed} sums
\[
 S_{p,j}=\left\{\sum_{i=1}^j\varepsilon_i b_i\bmod p:
                    \varepsilon_i\in\{-1,1\}\right\}.
\]
These equal the ordinary subset sums times two, translated by
$-\sum_{i=1}^j b_i$. Since $2$ and $6$ are units modulo $p$, fullness is unchanged by the sign representation or the normalization. The update from
$S$ is $(S+x)\cup(S-x)$, starting with $\{0\}$. Each set is symmetric
under negation. For $p\le19$ the implementation stores only absolute
residues and tabulates every transition. Larger moduli use bit
rotations in both directions. A full set cannot regain an omission.

For each surviving list, form the integer sums
$H=\sums(3b_1,\ldots,3b_{d-1})$ afresh, rejecting collisions. Put
$F_p=(\Z/p\Z)\setminus(H\bmod p)$. The conditions for an insertion are
\begin{align*}
 1\le e&\le D/2-3\sum b_i,\\
 e\bmod p&\in F_p-F_p \quad(5\le p\le y,\ p\text{ prime}),\\
 e&\notin H-H,\qquad
 3\mid e\ \Longrightarrow\ e>3b_{d-1}.
\end{align*}
\newpage\noindent Indeed, a missed residue in $H\cup(e+H)$ is an element of
$F_p\cap(e+F_p)$. The two halves intersect exactly when $e$ is a difference of two elements of $H$. Modulo $3$ there are at most
two residues, and restoring the factor two handles parity. When $3\mid e$, all axes are multiples of $6$.
The last inequality then selects the largest axis as the reserved one.
Otherwise the reserved axis is forced by its residue modulo $3$. The enumeration
is therefore both exhaustive and free of duplication.

\subsection{A Reproducible Enumeration}\label{sec:recursion}
The following recursion specifies the second search without any
lookup tables. Its parameters are a dimension $d\ge2$, an even diameter
limit $D$, and a prime cutoff $y\ge5$. Set $C=\lfloor(D-2)/6\rfloor$
and $Q=\{p:5\le p\le y,\ p\text{ prime}\}$. Begin with an empty
list $b$ and $S_p=\{0\}$ for every $p\in Q$.
\begin{enumerate}[leftmargin=*,label=\textup{\arabic*.},itemsep=4pt]
\item \textit{Bound the next entry.} Write $s=\sum b_i$ and
$r=d-1-|b|$. If $r=0$, go to step 3. Otherwise, try each integer
$x$ from one plus the last entry (from one for the empty list) through
\[
 \left\lfloor\frac{C-s-\binom r2}{r}\right\rfloor .
\]
\item \textit{Extend the list.} For each such $x$ form
$T_p=(S_p+x)\cup(S_p-x)$ modulo each $p\in Q$.
If any $T_p$ is full, skip $x$. Otherwise apply step 1 to the extended
list with states $T_p$. After all choices, return to the parent.
\item \textit{Test the integer sums.} Form
$H=\sums(3b_1,\ldots,3b_{d-1})$. Return if $|H|<2^{d-1}$.
For each $p\in Q$ compute the missing set $F_p$ of $H$.
\item \textit{Insert one step.} Try $e=1,\ldots,D/2-3s$. Skip multiples
of $3$ with $e\le3b_{d-1}$. Require $e\bmod p\in F_p-F_p$ for
every $p\in Q$ and $H\cap(e+H)=\varnothing$.
Output the sorted list $2e,6b_1,\ldots,6b_{d-1}$ for each success.
\end{enumerate}
The implementation steps through multiples of the product of primes
for which $F_p$ is a singleton. This does not remove any qualifying $e$,
since a singleton difference set consists only of zero.
For the main computation use $(d,D,y)=(8,32\,000,31)$.
Test every output directly at $37$, $41$, and $43$.

\paragraph{A three-dimensional check.}
Return to Figure~1 with $(d,D,y)=(3,32,7)$. The list $b=(2,3)$
uses all of $C=5$. Its half-scale sums are $H=\{0,6,9,15\}$,
with missing sets $F_5=\{2,3\}$ and $F_7=\{3,4,5\}$.
The only insertion within budget is $e=1$. Both missing sets contain
two consecutive integers, so $1$ belongs to both difference sets.
The translate $1+H=\{1,7,10,16\}$ is disjoint from $H$. Doubling
the combined sums gives the eight labels of Figure~1.
The complete search at these parameters produces just this one list.
\clearpage
\subsection{Counts and the Sharp Cutoff}
Table~\ref{tab:profile} gives the minima as successive prime tests
are added. The entries through $11$ follow from the formulas in Sections~\ref{sec:binary}--\ref{sec:eleven}. For $y=13,17,19,23,29$ we ran the second search with
inclusive diameter limits $4600,6800,9400,13\,500,22\,096$,
respectively. The corresponding list counts were $3$, $2$, $1$, $4$, and $178$.
Each minimum lies inside its search interval. At $29$ the second minimizing list is
\[
 (440,630,1020,1254,1260,1716,4830,4914).
\]

\begin{table}[!ht]
\centering\small
\begin{tabular}{rrrl}\toprule
$y$ & $D_8(y)$ & Count & Axes in original units\\
\midrule
$2$ & $510$ & $1$ & $(2, 4, 8, 16, 32, 64, 128, 256)$\\
$3$ & $764$ & $1$ & $(2, 6, 12, 24, 48, 96, 192, 384)$\\
$5$ & $958$ & $1$ & $(6, 10, 12, 30, 60, 120, 240, 480)$\\
$7$ & $1\,658$ & $1$ & $(6, 20, 30, 42, 90, 210, 420, 840)$\\
$11$ & $2\,594$ & $1$ & $(60, 66, 140, 168, 210, 330, 630, 990)$\\
$13$ & $4\,316$ & $1$ & $(84, 110, 150, 390, 462, 630, 840, 1650)$\\
$17$ & $6\,488$ & $1$ & $(42, 90, 240, 510, 588, 770, 1518, 2730)$\\
$19$ & $9\,224$ & $1$ & $(78, 330, 528, 798, 840, 1260, 1820, 3570)$\\
$23$ & $11\,842$ & $1$ & $(390, 798, 1320, 1470, 1540, 2040, 2100, 2184)$\\
$29$ & $16\,064$ & $2$ & $(440, 624, 630, 1260, 1650, 1716, 4830, 4914)$\\
$31$ & $22\,096$ & $1$ & $(870, 966, 1330, 1890, 2046, 4620, 5070, 5304)$\\
$37$ & $25\,546$ & $1$ & $(70, 120, 1140, 1500, 1716, 4914, 5460, 10626)$\\
$41$ & $30\,572$ & $1$ & $(780, 1092, 1530, 2090, 2772, 3828, 6510, 11970)$\\
$43$ & $>32\,000$ &  & \emph{No list in the search interval}\\
\bottomrule
\end{tabular}
\caption{Minimum diameters in dimension eight. Counts refer to unordered minimizing sets. The row for $43$ gives only a lower bound.}\label{tab:profile}
\end{table}

For $y=19,23,29$ we also ran the increasing-axis method
with the corresponding prime cutoffs. At the same diameter limits
the two methods returned precisely the same lists, including
both minimizers at $29$. In that comparison the increasing-axis
search used $604\,505$ starting pairs split into $31$ parts,
whereas the insertion search used $159\,559$ pairs in $17$ parts.

At $D=32\,000$ and $y=31$ the second program had $335\,921$
possible pairs $(b_1,b_2)$. Their zero-based lexicographic indices
were partitioned modulo $37$. Table~\ref{tab:counts} records the
combined counts. Of the $1095$ insertions passing the residue tests,
$14$ produced collisions between the two halves of the cube.

\begin{table}[!ht]
\centering\small
\begin{tabular}{lr@{\hspace{1.6em}}lr}\toprule
Stage & Count & Stage & Count\\
\midrule
Pairs & $335\,921$ & Six entries & $8\,558\,383\,860$\\
Three entries & $62\,946\,453$ & Seven entries & $70\,150\,452$\\
Four entries & $3\,914\,695\,424$ & Proper cores & $18\,679\,863$\\
Five entries & $31\,749\,615\,262$ & Trial insertions & $33\,429\,306$\\
Passing residue tests & $1\,095$ & Proper output lists & $1\,081$\\
\bottomrule
\end{tabular}
\caption{Insertion search through $31$ at diameter $32\,000$. Prefix counts precede the test for repeated integer sums.}\label{tab:counts}
\end{table}

\subsection{Why the Test at 41 Can Be Omitted}\label{sec:incidence}
For a saved list $a$, form all $256$ integer subset sums and put
\[
 B(a)=\{p\in\{37,41,43\}:|\sums(a)\bmod p|=p\}.
\]
Here $|\sums(a)\bmod p|$ denotes the number of distinct residues.
Recording only the first failure loses information. Table~\ref{tab:blocks}
records the entire set, including a zero for each absent pattern.

\begin{table}[!ht]
\centering\small
\begin{tabular}{lrlr}
\toprule
$B(a)$ & Lists & $B(a)$ & Lists\\
\midrule
$\varnothing$ & 0 & $\{37,41\}$ & 52\\
$\{37\}$ & 4 & $\{37,43\}$ & 90\\
$\{41\}$ & 0 & $\{41,43\}$ & 32\\
$\{43\}$ & 1 & $\{37,41,43\}$ & 902\\
\bottomrule
\end{tabular}
\caption{All failures at the last three primes among the $1\,081$ proper lists passing every test through $31$.}\label{tab:blocks}
\end{table}

Of the $1\,081$ lists, $1\,048$ fail at $37$. All $33$ remaining
lists fail at $43$, including the $32$ that fail at $41$.
The two tests at $37$ and $43$ therefore suffice after $31$.
The next examples show that neither $37$ nor $43$ can be omitted even if $41$ is retained. For example, the axes
\[
 (258,1380,1820,2310,2652,4830,6000,6138)
\]
give $B(a)=\{37\}$ and diameter $25\,388$.
The unique list with $B(a)=\{43\}$ is
\begin{equation}\label{eq:last}
 \LastAxes.
\end{equation}
Its diameter is $\LastSpan$. One omitted residue for each prime
from $2$ through $41$, in order, is
\[
 1,1,1,5,7,1,11,5,14,8,3,5,34.
\]
The sole omission at $41$ can also be checked by symmetry.
Complementary subsets sum to $D$. If a single class $r$ is omitted,
then $D-r$ is the same omitted class. Here
$D/2=15\,286\equiv34\pmod{41}$.

\begin{proof}[Proof of Theorem~\ref{thm:main} for admissible cubes]
The ordered computation excludes fully admissible lists up to the
bound. The insertion computation gives the sharper assertion about
which primes suffice, by Table~\ref{tab:blocks}. Equation~\eqref{eq:last}
shows that the cutoff cannot be reduced. Every admissible diameter
is even, so the next possibility after $32\,000$ is $32\,002$.
The upper bound follows from Szymkowiak~\cite{record}, with axes
\begin{equation}\label{eq:published}
 (2250,2442,4550,11220,18354,21840,23310,32340).
\end{equation}
Its $256$ subset sums are distinct and miss a class at every prime
through $251$. The next prime exceeds $256$.
\end{proof}

\subsection{The Exception for Small Primes}
If a set of primes represents every class modulo $p$, then it must
contain $p$ itself. For instance the set $\{5,7,11,13\}$ is admissible,
whereas $\{3,5,11,13\}$ covers all classes modulo $3$. Both are
proper two-dimensional cubes.

\begin{proof}[Proof of Theorem~\ref{thm:main}, prime cubes]
If the least vertex $m$ is greater than $\FinalPrime$, the covering
prime in the first assertion would divide a vertex larger than itself.
If $m=2$, every single step must be odd, and the sum of any two added to $2$
gives an even composite. For the remaining cases it suffices to
consider odd primes up to $\FinalPrime$. We checked all odd primes
through $67$, using a direct Eratosthenes sieve through $32\,067$.

For each odd $m$, work in half units, since all vertices are odd. At a
prefix with subset sums $H$, keep the nonnegative integers $t\le16\,000$
for which $m+2(t+H)$ consists entirely of primes. Starting from the
sieve at $H=\{0\}$, an axis $x$ must belong to this set $P$,
respect the increasing order and satisfy \eqref{eq:tri}. Reject
overlap of $H$ with $x+H$, then replace $P$ by $P\cap(P-x)$.
This identity follows by testing the two halves of the new cube.
The numbers of prefixes at lengths zero through six were
\[
 18,\quad 9\,800,\quad 821\,777,\quad 6\,884\,660,\quad
 1\,992\,190,\quad 2\,075,\quad 0.
\]
Here \eqref{eq:tri} always budgets for eight axes. No prefix could
reach length eight. Evenness gives the stated lower bound.
\end{proof}

For a second check, classify integers by trial division. For each
starting prime $m$ make a graph of positive even steps $x$ with
$m+x$ prime and $3x\le32\,000$. Join $x$ to $z$ if $m+x+z$
is prime. The first six steps of any qualifying cube are a clique
in this graph, since steps six, seven, and eight are each at least as large as the sixth. Enumerate increasing cliques with the same total budget.
For each extension, merge the sorted vertices with their translate,
testing primality and rejecting repetitions. The graph and sieve
counts agree at every depth through six for each starting prime.

\subsection{Smaller Dimensions}
For comparison, let $q_d$ be the first prime cutoff at which
$D_d(q_d)=A_d$. Repeating the second search at the indicated
dimensions gives the following table. The penultimate row records
the minimum just before the cutoff. The last row counts proper prime cubes of diameter at most $A_d-2$ with least vertex at most $q_d$.
\begin{center}
\begin{tabular}{lrrrrrr}\toprule
Dimension $d$ &2&3&4&5&6&7\\
\midrule
$A_d$ &8&32&82&302&1238&7792\\
$q_d$ &3&7&7&17&31&59\\
$D_d(q_d-1)$ &6&28&58&262&1226&7324\\
Small-start prime cubes &0&0&0&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
The entries covered by Proposition~\ref{prop:small} below require no enumeration.
For the other entries we save all lists up to a specified diameter at
a smaller cutoff, then retest them at each larger prime. For example,
the $1706$ lists for dimension seven through diameter $7792$ at
cutoff $29$ include three minimizers of diameter $4588$. Just one
list survives through $59$, and it is admissible. The complete
cutoff data are in \texttt{dimensions\_1\_to\_7.csv}.
The small-start counts use the same prime recursion as above with
the corresponding dimension and budget. If the least vertex exceeds $q_d$,
a prime cube passes every test through $q_d$. For a smaller least
vertex, the case $2$ is impossible and all other diameters are even.
Consequently $A_d$ is also
a lower bound on the diameter of a proper prime cube for
$2\le d\le7$. The prime tuples conjecture would imply equality
in each of these dimensions.

\newpage\subsection{Changing the Known Upper Example}
\begin{proposition}\label{prop:overlap}
A proper admissible eight-dimensional cube of diameter at most
$116\,306$ sharing at least four axes with \eqref{eq:published}
has exactly those eight axes.
\end{proposition}
\begin{proof}
For each of the $\binom84=70$ four-element subsets of
\eqref{eq:published}, initialize the feasible translations of the
first search with that subset. Start the first free axis at one in
half units, regardless of the fixed values, and order only the four
free axes. Apply \eqref{eq:tri} to their remaining budget and the
same terminal checks. Each run produced one completion, which after
sorting was \eqref{eq:published}. Every list in the statement is
included in at least one run.
\end{proof}

\section{Initial Cutoffs and Binary Extensions}\label{sec:binary}

The first three cutoffs illustrate a recurring feature. A short
initial list separates the sums into residue classes. The remaining
axes then fill intervals within the classes.
\begin{proposition}\label{prop:small}
Each minimum in the table has a unique minimizing set of axes.
\[
\begin{array}{ccll}
y & \text{range} & D_d(y)&\text{axes}\\
\midrule
2 & d\ge1 & 2(2^d-1) & 2\cdot2^j\quad(0\le j<d)\\
3 & d\ge2 & 6\cdot2^{d-1}-4 & 2,\ \ 6\cdot2^j\quad(0\le j<d-1)\\
5 & d\ge3 & 30\cdot2^{d-3}-2 & 6,10,12,\ \ 30\cdot2^j\quad(0\le j<d-3).
\end{array}
\]
\end{proposition}
\begin{proof}
If $k$ positive axes have $2^k$ distinct sums, their total is at
least $2^k-1$. Equality forces the increasing axes to be successive
powers of two, since after an initial interval of sums $[0,L]$
the next axis must be $L+1$. All axes are even by the test modulo
$2$. Moreover, two nonzero residues modulo $3$ already have subset
sums covering all three classes. For $y=2$, divide by $2$ and apply the interval argument.
For $y=3$, reserve one even step, taking the only step not divisible
by $3$ if it exists. The other $d-1$ steps contribute at least
$6(2^{d-1}-1)$ and the reserved one at least $2$. Equality fixes
the reserved step and all binary multiples of $6$. The two sets of
sums then lie in different classes modulo $3$.

For the last row put $M=2^{d-3}$. Suppose $D\le30M-2$, and write
the axes as $2e$ and $6b_1,\ldots,6b_{d-1}$. The $4M$ distinct
sums of the $b_i$ lie in $[0,5M-1]$. At most four classes modulo $5$ occur, because the full
cube passes that test and $6$ is a unit modulo $5$. Each can contain
at most $M$ sums, so all four have exactly $M$. To leave any
omission when adjoining $2e$ requires $5\mid e$. Thus
$\sum b_i\le5M-2$. Equality is necessary to fit the four classes,
and $e=5$. The sums are precisely the integers in $[0,5M-2]$
with residues $0,1,2,3$ modulo $5$. Representing $1$ and $2$ forces both as axes, since a second
copy of $1$ is impossible. These two axes already give four residues,
so every remaining axis is a multiple of $5$. Division of these
remaining axes by $5$ gives the binary equality case. Conversely
the displayed axes give exactly these sums before restoring the
scale and adjoining $2e$, which separates the two copies modulo $3$.
\end{proof}

\section{An Exact Minimum for the First Four Primes}\label{sec:seven}

We first record two elementary facts. If a nonempty proper subset of
$\mathbb Z/p\mathbb Z$ is translated by a nonzero residue, its union with
the translate grows by at least one. Indeed, that residue generates the
group. Consequently at most $p-2$ axes of a cube missing a class modulo $p$
can be nonzero modulo $p$. Also, replacing any axis by its negative translates
the multiset of subset sums. This preserves residue multiplicities up to
translation. We use sign changes only in modular arguments.

\begin{theorem}\label{thm:seven}
For every $d\ge5$,
\[
 D_d(7)=210\cdot 2^{d-5}-22.
\]
The unique minimizing set of axes is
\[
 \{6,20,30,42,90\}\ \cup\ \{210\cdot 2^j:0\le j<d-5\}.
\]
\end{theorem}

The proof counts the subset sums in one residue class at a time. A high
multiplicity constrains the diameter, since the sums in that class must be
distinct as integers. We need the following small calculation.

\begin{lemma}\label{lem:seven}
Let $m\ge2$ and let $C$ be the multiset of all $2^m$ subset sums of $m$
integers modulo $7$. If its support omits a residue, some class occurs at
least $2^{m-2}$ times. Suppose moreover that no class occurs more often
and the support has size at most five. Then the nonzero entries of the
original list, up to individual signs and order, are of one of the following two types.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
 \item two entries $u,v$ with $u\ne\pm v$,
 \item three entries $u,u,2u$. In this case the support consists of five
 terms in progression with difference $u$, and the three middle classes
 each occur $2^{m-2}$ times.
\end{enumerate}
\end{lemma}

\begin{proof}
Delete zero entries, which double all multiplicities on reinsertion.
There remain $t\le5$ entries. If their absolute residue classes
$\{\pm u\}$ are all the same, the largest multiplicity is
$\binom{t}{\lfloor t/2\rfloor}>2^{t-2}$ for $0\le t\le5$,
including the empty list. Otherwise, two distinct absolute classes
already give four residues. Each further entry increases the support,
so $t\le4$. Three different absolute classes give all residues, since
the subset sums of $1,2,3$ contain $0,\ldots,6$.

Two different entries up to sign give the first case. For $t=3$ or $4$,
normalize a repeated class to $1$ by multiplication by a unit. The other
class is represented by $2$ or $3$. For $t=3$ the lists $(1,1,2)$ and
$(1,1,3)$ have multiplicities $(1,2,2,2,1)$ and $(1,2,1,1,2,1)$,
respectively.
For $t=4$, two copies of each class give all residues, as does
$(1,1,1,3)$. The remaining list $(1,1,1,2)$ has multiplicities
$(1,3,4,4,3,1)$. These counts give both conclusions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:seven}]
Set $T=2^{d-5}$. Consider a proper cube of diameter $D\le210T-22$
which passes the four tests. Its axes are even and all but at most one
are divisible by $3$. Reserve the exceptional axis, or any one if
there is no exception. Write the axes as
\[
 2e,\quad 6b_1,\ldots,6b_{d-1},\qquad s=\sum b_i.
\]
The $16T$ subset sums of the $b_i$ are distinct in $[0,s]$.
Since $6s+2e\le210T-22$ and $e\ge1$, we have $s\le35T-4$.
Each class modulo $35$ can therefore hold at most $T$ sums.

\smallskip\noindent\textit{Reduction modulo 5.}
Each class modulo $5$ holds at most $6T$ sums, since at most six
classes modulo $7$ occur. At most three of the $b_i$ are nonzero
modulo $5$. Zero or one would put at least $8T$ sums in one class,
as would two in the same absolute class. With three, all three must
belong to one absolute class, since two different classes already give
four residues. The multiplicities are then proportional to $1,3,3,1$,
so one class contains $6T$ sums. Its six occupied classes modulo $35$
each contain $T$ sums. The full cube must then have $5\mid e$ and
$7\mid e$, since one more nonzero shift would fill the corresponding
modulus. Thus $s\le35(T-1)+19$. All six classes would need their
least representatives in $[0,19]$, which is impossible for six numbers
congruent modulo $5$.

Exactly two entries $x<y$ therefore lie outside $5\mathbb Z$, with
$x\not\equiv\pm y\pmod 5$. Their four residues force $5\mid e$.
Write the remaining $m=d-3$ entries as $5c_1,\ldots,5c_m$.
The $4T$ subset sums of the $c_i$ miss a class modulo $7$. Each
residue occurs at most $T$ times by the bound modulo $35$ on the
$b_i$ sums. Lemma~\ref{lem:seven} gives a class of multiplicity $T$.
Consequently
\begin{equation}\label{eq:budget}
 \sum c_i=7(T-1)+g,\qquad g\ge0,\qquad
 3(x+y+5g)+e\le94.
\end{equation}
Since $e\ge5$ and $x+y\ge3$, we have $g\le5$.
Every residue of multiplicity $T$ has its least representative in
$[0,g]$.

\smallskip\noindent\textit{Reduction modulo 7.}
Divide the original axes by $30$ modulo $7$. The resulting residues
are $c_1,\ldots,c_m,3x,3y,e$, since $5^{-1}\equiv3$ and $15^{-1}\equiv1\pmod 7$. If the $c_i$ sums cover six classes,
then $x,y,e$ are all divisible by $7$. This would require $x+y\ge21$
and $e\ge35$, contrary to \eqref{eq:budget}.

Consider case \textup{(ii)} of the lemma. Three classes of multiplicity
$T$ give $g\ge2$. At most one of $3x,3y,e$ can be nonzero modulo $7$.
If $7$ divides both $x$ and $y$, the left side of \eqref{eq:budget}
is at least $3(21+10)+5=98$. Hence $35\mid e$, one of $x,y$ is
divisible by $7$, and \eqref{eq:budget} gives $x+y\le9$.
The restriction modulo $5$ now forces $(x,y)=(1,7)$ and $g=2$.
The three middle classes must be $0,1,2$, so the common difference
is $\pm1$ modulo $7$. The support is $\{-1,0,1,2,3\}$. Adding the
shift $3x=3$ fills all seven classes, a contradiction.

It remains to consider case \textup{(i)}. Let $a<b$ be the two
positive entries among the $c_i$ not divisible by $7$. The other
$m-2$ entries, divided by $7$, have $T$ distinct subset sums.
Their sum is at least $T-1$, so $a+b\le g\le5$.
The four residues from $a,b$ imply that at least one of $x,y,e$
is divisible by $7$. If $g=5$, then \eqref{eq:budget} leaves
$x+y\le4$ and $e\le10$, which is impossible.

For $(a,b)=(1,2)$ the support is $\{0,1,2,3\}$. Any shift by
$\pm3$ fills all classes. If $35\mid e$, then $x+y\le4$ and
$x=1$, giving such a shift. Otherwise one of $x,y$ is a multiple
of $7$ and $x+y\le14$. The multiple is $7$ and the other entry is
$1,4$ or $6$ by the modulo $5$ condition. Entries $1$ and $6$ again
give a shift by $\pm3$. Entry $4$ gives a shift by $-2$, leaving
just one omission, which the nonzero shift by $e$ fills.

For $(a,b)=(1,3)$ the budget forces $g=4$, $x+y\le9$ and $e<35$.
As before $(x,y)=(1,7)$, leaving $e=5$ or $10$.
The residues $\{0,1,3,4\}$ together with their translate by $3x$
miss exactly $2$ and $5$. The two omissions must differ by $e$
up to sign, so $e=10$. Equality holds in \eqref{eq:budget}.

The remaining $m-2$ entries divided by $7$ sum to exactly $T-1$.
Their subset sums fill $[0,T-1]$ once each. In increasing order each
entry must equal one plus the sum of its predecessors, to avoid a
collision or a gap. They are the powers of two in the statement.
Conversely, the resulting $c_i$ have distinct sums since $1,3$
give distinct residues modulo $7$ and the other entries give binary
multiples of $7$. The entries $x,y$ separate the four choices
modulo $5$, and $2e$ separates two copies modulo $3$. The preceding
residue calculations verify all four tests. This proves attainment
and uniqueness.
\end{proof}

\section{An Exact Minimum for the First Five Primes}\label{sec:eleven}

Adding the prime $11$ changes the initial block of axes and the scale
of the powers of two. We give a finite verification in which the largest
list to check has length $17$, independently of the dimension.

\begin{theorem}\label{thm:eleven}
For every $d\ge8$,
\[
 D_d(11)=2310\cdot2^{d-8}+284.
\]
The unique minimizing set consists of
\begin{equation}\label{eq:eightbase}
 B=\{60,66,140,168,210,330,630,990\}
\end{equation}
and the axes $2310\cdot2^j$ for $0\le j<d-8$.
\end{theorem}

\paragraph{Attainment and base case.}
The $256$ subset sums of $B$ are distinct even modulo $2310$.
They occupy $1,2,4,6,10$ classes modulo $2,3,5,7,11$, respectively.
Both assertions follow by listing the subset sums. The additional
axes have distinct subset sums and are multiples of $2310$, so the
union of the two blocks is proper and passes the same tests. Its
diameter is $2594+2310(2^{d-8}-1)$.

The assertion of minimality and uniqueness for $d=8$ is a small finite
check, which we specify here.
As in the previous proof write the axes as $2e$ and $6b_i$. List all
increasing positive $7$-tuples of sum $s\le432$ whose subset sums are
distinct and miss a class for each of $5,7,11$. There are $69$ such
tuples. For each, try $1\le e\le1297-3s$ and check the original conditions.
If all axes are multiples of $6$, reserve the largest as $2e$ to avoid
duplication. Only \eqref{eq:eightbase} remains. The supplementary
code includes a separate short verification of this base case.

\paragraph{A dimension-independent restriction.}
Suppose $d\ge9$, put $T=2^{d-8}$, and consider a qualifying cube
with $D\le2310T+284$. As before write $D=6s+2e$, where $s$ is the
sum of $n=d-1$ entries $b_i$. Put $W=385=5\cdot7\cdot11$. We have
\begin{equation}\label{eq:width}
  s\le WT+\left\lfloor (142-e)/3\right\rfloor\le WT+47.
\end{equation}
Let $r$ count the $b_i$ not divisible by $W$. We will show $r\le7$.
At most $3+5=8$ entries are nonzero modulo $35$, and among the
multiples of $35$ at most $9$ are nonzero modulo $11$. Thus $r\le17$.

First reduce the $b_i$ modulo $35$. Each residue class occurs at
most $10T+2$ times among the $128T$ distinct sums. Indeed, in each
complete block of $385$ consecutive integers, one of the eleven
positions in that class is excluded by the test modulo $11$. The
remaining segment of at most $48$ integers adds at most two positions.
Hence the largest relative multiplicity modulo $35$ is at most
\[
 \frac{10T+2}{128T}\le\frac{11}{128}.
\]
Deleting zero entries and changing signs preserves this largest
relative multiplicity.

Assume $8\le r\le17$. Replace each nonzero residue modulo $W$ by its
absolute representative $a_i$ in $[1,192]$, and write $N(c)$ for the
number of subsets of this list summing to $c$ modulo $W$. Equal
entries retain different indices. Set $U=2^{r-7}$, so that
$T=2^{n-r}U$. For some fixed translation $z$, the class
$v=(c+z)\bmod W$ contains exactly $2^{n-r}N(c)$ original sums.
By \eqref{eq:width}, at most $T+1$ fit. In particular $N(c)\le U+1$.

Let $e_0$ be the least positive integer for which the subset sums of
$3a_1,\ldots,3a_r,e_0$ miss a class for each of $5,7,11$.
The signs change each support only by a translation, so
$e_0\le e$. It suffices to try $1$ through $W$, since $W$ itself
does not enlarge any support. Put $g=\lfloor(142-e_0)/3\rfloor$.
Let $P$ consist of the integers below $W$ obtainable by adding
one of $0,a_i,W-a_i$ for each $i$. This overestimates the possible
small subset sums. Indeed, no positive multiple of $W$ can enter a
sum below $W$, and every contributing $b_i$ must equal its least
positive residue.

For every $c$ with $N(c)\ge U$, at least $T$ positions in class $v$
must fit in $[0,WT+g]$. This gives three necessary conditions.
\begin{align}
 v&\le W+g, \label{eq:fit}\\
 v>g&\ \Longrightarrow\ v\in P, \label{eq:start}\\
 N(c)>U&\ \Longrightarrow\ v\le g\ \text{and}\ v\in P.
 \label{eq:extra}
\end{align}
For \eqref{eq:fit}, the $T$th position is $v+W(T-1)$.
For \eqref{eq:start}, omitting the position $v$ would require using
$v+WT$. For \eqref{eq:extra}, at least $T+1$ positions are required.
These arguments also cover negative $g$.

\paragraph{Finite check.}
The following procedure allows all translations $z$, including ones
unattainable by sign choices. For odd $M$ write
$\|x\|_M=\min(x\bmod M,(-x)\bmod M)$. All lists in the procedure
are multisets.
\begin{enumerate}[leftmargin=*,itemsep=2pt,topsep=3pt]
\item List the nondecreasing lists of length at most eight in $[1,17]$
whose subset sums miss a class modulo $5$ and $7$. Retain those with
largest relative multiplicity modulo $35$ at most $11/128$.
\item For each entry $u$, choose any $a\in[1,192]$ with $\|a\|_{35}=u$.
Order choices within equal groups. Adjoin up to nine entries chosen
with repetition from $35,70,105,140,175$. Keep $r\ge8$ and require
an omission modulo $11$.
\item Compute $N$ by starting at a unit mass at zero and replacing the
current counts $f(c)$ by $f(c)+f(c-a_i)$ for each entry.
Discard if $\max N>U+1$. Test \eqref{eq:fit}--\eqref{eq:extra} for
all $z=0,\ldots,384$, requiring a single $z$ to work for every
crowded class.
\end{enumerate}
\begin{table}[tb]
\centering\small
\begin{tabular}{rrrrr}\toprule
$r$ & Lifts omitting a class mod $11$ & $\max N\le U+1$ & $\max N\le U$ & Left\\
\midrule
8  & 997\,260 & 163\,485 & 12\,105 & 0\\
9  & 450\,660 & 4\,485 & 2\,775 & 0\\
10 & 174\,495 & 300 & 300 & 0\\
11 & 58\,125  & 15 & 15 & 0\\
12 & 16\,440  & 0 & 0 & 0\\
13 & 3\,915   & 0 & 0 & 0\\
14 & 795      & 0 & 0 & 0\\
15 & 135      & 0 & 0 & 0\\
16 & 15       & 0 & 0 & 0\\
17 & 0        & 0 & 0 & 0\\
\midrule
Total & 1\,701\,840 & 168\,285 & 15\,195 & 0\\
\bottomrule
\end{tabular}
\caption{Finite check for the five-prime minimum. The final column counts lists admitting a common translation in Equations~\eqref{eq:fit}--\eqref{eq:extra}.}\label{tab:finite}
\end{table}

This lists every possible folded multiset. The first step retains
$69$ lists. These are folded multisets modulo $35$, a different
collection from the $69$ integer tuples in the base case. Table~\ref{tab:finite} gives the remaining counts.
No list passes the last test. The program \texttt{mod385.cpp} implements
these loops, using only the fact that a full support stays full for
early termination. This concludes the exclusion of $r\ge8$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:eleven}]
At least $d-8$ of the original axes are divisible by $2310$.
Choose $d-8$ such axes. After division by $2310$ they have $T$
distinct sums, so their contribution is at least $2310(T-1)$.
The other eight axes form a proper subcube passing the five tests.
The base case gives a contribution at least $2594$. Equality requires
the eight axes in \eqref{eq:eightbase} and, by the interval argument
in Theorem~\ref{thm:seven}, the stated powers of two after division.
\end{proof}

\section{Bounds for Growing Cutoffs}\label{sec:growth}

For fixed $y$, the smallest multiple of $W_y$ strictly greater than
$D_d(y)$ can be added as a new axis. Thus $(D_d(y)+W_y)/2^d$ is
nonincreasing. It is bounded below by zero, and $W_y/2^d$ tends to
zero. This proves existence of the first limit below. Write
\[
 L(y)=\lim_{d\to\infty}\frac{D_d(y)}{2^d},\qquad
 k_p=\lfloor\log_2(p-1)\rfloor,\qquad K(y)=\sum_{p\le y} k_p .
\]
The formulas above give $L(y)=W_y/2^{K(y)}$ for $2\le y<13$.
There is a simple construction giving this upper bound for any $y$.
For each prime $p\le y$ take the axes $(W_y/p)2^j$ for $0\le j<k_p$.
Reduction modulo $p$ identifies the selected indices in that block,
and at least one class is missed. Add successive binary multiples of
$W_y$ to reach any dimension $d\ge K(y)$. The resulting bound is not
always sharp. We next describe a more efficient construction.

\begin{theorem}\label{thm:growth}
There are absolute constants $C_1,C_2$ such that for $y\ge3$ and
$d\ge C_1 y$,
\[
 D_d(y)\le 2^d\exp\!\left(C_2\sqrt{y/\log y}\right).
\]
In addition,
\[
 L(y)\le\frac{W_y}{2^{K(y)}}\begin{cases}
 11/16 & (29\le y<31),\\
 473/1024 & (y\ge31).
 \end{cases}
\]
\end{theorem}

\begin{proof}
We first give a construction for one prime $p$. Choose integers
$h,t\ge0$ and $b\ge1$, and set $m=\lceil 2^h/b\rceil$. For each
$0\le i<h$ choose $\beta_i\in\{2^i,-2^i\}$ with least nonnegative
residue $r_i$ modulo $b$ at most $b/2$. Choose $0\le u_i<m$ so that
\[
 u_i\equiv (r_i-\beta_i)/b\pmod m.
\]
Assume
\begin{equation}\label{eq:single}
 \sum_{i<h}r_i+b(2^t-1)\le p-2.
\end{equation}
Use the $h+t$ axes
\[
 r_i+p u_i\quad(0\le i<h),\qquad (b+p)2^j\quad(0\le j<t).
\]
A subset sum has the form $S+pV$, where
\[
 S=\sum_{i\in I} r_i+bB,\qquad V=\sum_{i\in I}u_i+B,\qquad
 0\le B<2^t.
\]
Equality modulo $pm$ of two such sums implies equality of $S$ as
integers by \eqref{eq:single}, and equality of $V$ modulo $m$.
But
\[
 S-bV\equiv\sum_{i\in I}\beta_i\pmod{bm}.
\]
The signed binary weights on the right have distinct subset sums
in an interval of length $2^h-1<bm$, so $I$ is determined.
Then $S$ determines $B$. Thus all sums are distinct modulo $pm$,
and $p-1$ is missed modulo $p$. In particular none of the axes is
zero modulo $pm$. We may take their representatives in $[1,pm-1]$.

Choose one block at each prime, writing $m_p$ for its auxiliary
integer. Let $M_p$ be the product of $m_q$ over primes $q$
preceding $p$ in a chosen order. We require $p\nmid M_p$ for
every $p$. Increasing order
works whenever $m_q\le q$ for all $q$. Multiply the block for $p$
by $(W_y/p)M_p$.
Write $M=\prod_{p\le y}m_p$ and $\ell=\sum_{p\le y}(h_p+t_p)$.
Modulo $p$ only its own block contributes and its multiplier is a
unit. Hence the omissions persist. Suppose two sums agree modulo
$W_yM$. The unscaled difference in each block is $p z_p$ for
some integer $z_p$. Dividing by $W_y$ gives
\[
 \sum_{p\le y} M_p z_p\equiv0\pmod M.
\]
Suppose $p$ indexes the first block in which the choices differ.
All earlier differences are zero. After division by $M_p$, every
later term and the new modulus are divisible by $m_p$. Hence
$m_p\mid z_p$. The two unscaled sums in this block agree modulo
$pm_p$, contradicting the single-prime injectivity. Thus all sums
are distinct modulo $W_yM$.

Each scaled axis is less than $W_yM$. Append $d-\ell$ axes
$W_yM2^j$, starting with $j=0$. For $d\ge\ell$ this yields
\begin{equation}\label{eq:product}
 \frac{D_d(y)}{2^d}
 \le \left(1+\frac{\ell}{2^{d-\ell}}\right)
 \prod_{p\le y}\frac{p m_p}{2^{h_p+t_p}} .
\end{equation}
The basic binary construction uses $h=0,b=1,t=k_p$. At $p=29$,
take $h=5,b=3,t=3$. All five $r_i$ equal one, so
$5+3(8-1)=26\le27$. Here $m=11$ and there are eight axes.
The eight local axes are $1,30,291,88,175,32,64,128$.
Their $256$ sums occupy $256$ classes modulo $319$ and $27$
classes modulo $29$.
The factor $29/16$ is replaced by $29\cdot11/256$.
At $p=31$ take $h=7,b=3,t=3$. Now $7+3(8-1)=28\le29$ and
$m=43$. The factor $31/16$ is replaced by $31\cdot43/1024$.
Use these replacements where available and the basic choice elsewhere.
Place the $31$ block last, even when $43$ occurs, to keep every
multiplier a unit at its own prime. Passing to the limit gives
the stated factors since $(11/16)(43/64)=473/1024$.

Finally, for each sufficiently large $p$ let
$h=\lfloor\log_2 p\rfloor$, let $R=2^t$ be the smallest power of
two at least $\sqrt{p\log p}$, and take
$b=\lfloor(p-2)/(R+h)\rfloor$. Then $b\ge1$, $m\le p$ and
\eqref{eq:single} follows from $r_i\le b/2$. We have
\[
 \frac{pm}{2^hR}
 \le\frac{p}{bR}+\frac{p}{2^hR}
 \le 1+O\!\left(\frac hR+\frac Rp+\frac1R\right)
 =1+O\!\left(\sqrt{\frac{\log p}{p}}\right).
\]
Here $bR\ge(p-2)R/(R+h)-R$. Use the basic choice at the finitely
many smaller primes. The estimate $\pi(x)\ll x/\log x$
\cite[Section 27.12]{dlmf} implies $\ell=O(y)$ and
\[
 \sum_{p\le y}\sqrt{\frac{\log p}{p}}
 \ll \sqrt{\frac{y}{\log y}} .
\]
Indeed, an interval $(2^{j-1},2^j]$ contributes $O(2^{j/2}/\sqrt j)$
for $j\ge2$. Taking logarithms in \eqref{eq:product} proves the
theorem, since $\log(1+\ell)=O(\log y)$ is absorbed in the bound.
\end{proof}

The growth condition on $d$ is essential to this argument. It does
not allow the substitution $y=2^d$ for full admissibility.

\subsection{Optimal Blocks at a Single Prime}
For a prime $p$, write $E_d(p)$ for the minimum diameter with
only the test at $p$. As before, appending a multiple of $p$
gives a limit $L_p^*=\lim_{d\to\infty}E_d(p)/2^d$.

\begin{proposition}\label{prop:peak}
For $p\le23$ we have $L_p^*=p/2^{k_p}$. The next two values are
\[
 L_{29}^*=\frac{29\cdot11}{256},\qquad
 L_{31}^*=\frac{31\cdot43}{1024}.
\]
As $p\to\infty$ we have $L_p^*=1+O(\sqrt{\log p/p})$.
\end{proposition}

\begin{proof}
Let $\mu_p$ be the smallest possible largest proportion in a residue
class of a multiset of subset sums which misses at least one class
modulo $p$. Repeated entries are allowed, and the empty subset is
included. For a proper cube the sums in a class are spaced at least
$p$ apart. Hence
\[
 E_d(p)\ge p(2^d\mu_p-1).
\]
Delete zero entries modulo $p$ and change signs to put all entries
in $[1,\lfloor p/2\rfloor]$. These changes preserve the largest
proportion. There are at most $p-2$ remaining entries, by the
growth observation in Section~\ref{sec:seven}.

Enumerate nondecreasing lists starting with the empty list. Initially
$f(0)=1$ with other counts zero. On appending $x$, use
$f_{\rm new}(c)=f(c)+f(c-x)$ with indices modulo $p$. Discard a list
once every count is positive. Among retained lists of length $n$
minimize $2^{-n}\max_c f(c)$ over all lengths. The complete counts
and minima below include the empty list in each enumeration.
\begin{center}
\small
\begin{tabular}{r r l@{\hspace{3em}}r r l}
\toprule
$p$ & Lists & $\mu_p$ & $p$ & Lists & $\mu_p$\\
\midrule
2 & 1 & $1$ & 17 & 3\,271 & $1/16$\\
3 & 2 & $1/2$ & 19 & 6\,961 & $1/16$\\
5 & 8 & $1/4$ & 23 & 27\,809 & $1/16$\\
7 & 28 & $1/4$ & 29 & 173\,958 & $11/256$\\
11 & 241 & $1/8$ & 31 & 304\,406 & $43/1024$\\
13 & 615 & $1/8$ & & & \\
\bottomrule
\end{tabular}
\end{center}
A second calculation uses signed sums in descending axis order.
The two programs agree also on the number of lists attaining
each minimum. The basic blocks and the two replacements in
Theorem~\ref{thm:growth}, used at one prime and extended by binary
multiples of $pm_p$, attain these lower bounds in the limit.
For large $p$ the last construction in that proof gives the
upper estimate, while $\mu_p\ge1/(p-1)$ gives the lower estimate.
\end{proof}

Optimality at individual primes does not establish optimality of their
product. For comparison, let $r_y=\sum_{p\le y}(p-2)$ and let $\varphi$
denote Euler's totient function. At most $r_y$ axes are nonzero
modulo $W_y$. Their subset sums occupy at most $\varphi(W_y)$
classes. Deletion of the zero axes leaves relative multiplicities
unchanged, so the largest is a multiple of $2^{-r_y}$ at least
$1/\varphi(W_y)$. Counting distinct integers in this one class gives
\[
 L(y)\ \ge\ \frac{W_y}{2^{r_y}}
 \left\lceil\frac{2^{r_y}}{\varphi(W_y)}\right\rceil .
\]
This is strictly larger than $W_y/\varphi(W_y)$ whenever $y\ge7$,
since then $3\mid\varphi(W_y)$.

\section{An Interaction Between the Primes 7 and 13}\label{sec:joint}

The optimal single-prime constants for $7$ and $13$ are $7/4$ and
$13/8$. Testing the two primes together allows a smaller limiting
diameter than their product predicts. For a finite set $P$ of
primes write $L_P^*$ for the limiting minimum diameter divided by
$2^d$, testing just $P$. Existence follows as in
Section~\ref{sec:growth} with the product of the primes in $P$.

\begin{theorem}\label{thm:joint}
We have
\[
 L_{\{7,13\}}^*=\frac{637}{256}
  =\frac78 L_7^*L_{13}^*,\qquad
 L(13)=\frac{105\,105}{8192},\qquad
 L(17)=\frac{17}{16}L(13).
\]
More generally, for $y\ge13$,
\[
 L(y)\le\frac{W_y}{2^{K(y)}}\begin{cases}
 7/8 &(13\le y<29),\\
 77/128 &(29\le y<31),\\
 3311/8192 &(y\ge31).
 \end{cases}
\]
\end{theorem}

In particular, $13$ is the first prime cutoff at which $L(y)$
is strictly smaller than the product of the separate limits
over all primes through $y$. Up to $11$, the exact formulas in
Sections~\ref{sec:binary}--\ref{sec:eleven} give equality.

\paragraph{A joint construction.}
Take the eight axes
\begin{equation}\label{eq:joint}
 14,\ 51,\ 78,\ 105,\ 106,\ 161,\ 196,\ 351.
\end{equation}
The $256$ subset sums of the axes in Equation~\eqref{eq:joint} occupy $6$ classes modulo $7$, $12$ modulo $13$,
and $62$ modulo $91$. The largest multiplicity modulo $91$ is $7$.
All sums are distinct modulo $637=7\cdot91$. These assertions can
be checked by direct enumeration, as in \texttt{mixed.py}.
Appending binary multiples of $637$ gives the joint upper bound.

For the full list of primes apply the combination argument of
Theorem~\ref{thm:growth} with $7$ and $13$ treated as one modulus
$n=91$ and auxiliary integer $m_n=7$. Place this block first.
The same argument works for pairwise coprime moduli, since
reduction modulo each modulus isolates its block and the multiplier
is a unit. For $91$, reducing further modulo its prime factors
preserves the two omissions. The other primes use their basic
blocks, with the replacements at $29$ and $31$ if present and with
$31$ last. This replaces the factor $91/32$ by $637/256$.
In particular, at $y=13$ there are $14$ initial axes with period
$7W_{13}=210\,210$. At $17$ there are four more axes, with
period multiplied by $17$. These give the asserted upper bounds.

\paragraph{A concentration calculation.}
For a set $P$ of primes let $\mu(P)$ minimize the largest proportion
of subset sums in a class modulo $\prod_{p\in P}p$, over finite
lists omitting a class at every prime in $P$. Here the integers
need not have distinct sums, and the proportions count subsets by
index. The spacing argument gives
\begin{equation}\label{eq:joint-lower}
 L_P^*\ge \mu(P)\prod_{p\in P}p .
\end{equation}

\begin{lemma}\label{lem:joint}
Every such list for $P=\{7,11,13\}$ puts at least $7/2048$ of its
subsets in a single class modulo $1001$.
\end{lemma}
\begin{proof}
Suppose the largest proportion is strictly smaller than $7/2048$.
For a projection onto any nonempty $J\subseteq P$, each class
in that projection splits into at most $\prod_{p\in P\setminus J}(p-1)$
occupied classes. Consequently every relative multiplicity in the
projection must be strictly below
\begin{equation}\label{eq:projection}
 \frac{7}{2048}\prod_{p\in P\setminus J}(p-1).
\end{equation}
Zero entries can be deleted from a projection without changing its
proportions. In all three coordinates together there are at most
$5+9+11=25$ nonzero entries, counting each row once.

Represent each row by its residues in the three coordinates.
Changing the sign of a row translates all subset sums, and scaling
a coordinate by any unit permutes its residue classes. For each
coordinate separately, take the absolute representatives of its
nonzero entries, sort them and keep the lexicographically least
such list under scaling by a unit. These choices can be made
simultaneously. The relative signs between coordinates will be
restored in the matching step. Enumerating as in
Proposition~\ref{prop:peak} and enforcing \eqref{eq:projection}
gives $7$, $28$ and $72$ lists at $7$, $11$ and $13$.

For two coordinates match any submultiset of the first list with
one of equal size from the second. Allow both relative signs in
each matched pair. Give each unmatched entry a zero in the other
coordinate. To avoid duplicates, make the first nonzero entry
of each row positive in absolute representatives and sort rows
with equal first coordinate by their second coordinate.
The table gives the counts after matching and after testing the bound.
\begin{center}
\small
\begin{tabular}{lrr}
\toprule
Coordinates & Pair lists & Passing \eqref{eq:projection}\\
\midrule
$7,11$ & $12\,556$ & $475$\\
$7,13$ & $41\,712$ & $3\,250$\\
$11,13$ & $845\,828$ & $7\,825$\\
\bottomrule
\end{tabular}
\end{center}
For reproducibility, a projection of length $n$ passes precisely
when its largest count, computed by cyclic addition, multiplied
by $2048$ is less than $7\cdot 2^n\prod_{p\in P\setminus J}(p-1)$.

Combine the first two projections with common coordinate $7$ and
require the third. There are $28\,640\,162$ triples of pair lists
whose one-coordinate lists agree. For each row with nonzero
$7$-coordinate, identify it with a row of the other projection
having that same positive coordinate. Try all bijections within
each group, ordering the assigned values within repeated rows.
If one of the other two coordinates is nonzero, consume the
corresponding pair in the third list, up to simultaneous sign.
An absent pair precludes this assignment. The remaining pairs in
the third list give exactly the rows with zero $7$-coordinate,
since the one-coordinate lists agree. This produces $7\,296\,443$
lists to test. None satisfies \eqref{eq:projection} for $J=P$.

As a separate check, join the two projections with common coordinate
$13$. Permute all values from the $(13,11)$ list within equal groups
of positive $13$-coordinates, and independently match the rows
with a zero there, allowing both signs. Test the projection onto
$7,11$ before the final count. This second enumeration allows
repetitions. It generates $45\,304\,120$ assignments, of which
$19\,292\,026$ pass the third projection and none pass the final
test.
\end{proof}

\begin{proof}[Proof of the lower bounds in Theorem~\ref{thm:joint}]
A list for $\{7,13\}$ can be multiplied by $11$ and augmented
with $91,182,364$. The eight choices of the new entries lie in
different classes modulo $11$, since $91$ is invertible there and
the multipliers $1,2,4$ give all sums from $0$ to $7$. Each original proportion modulo
$91$ splits into eight equal parts modulo $1001$. The lemma gives
$\mu(\{7,13\})\ge7/256$, proving the first equality
by \eqref{eq:joint-lower}.

For all primes through $13$, first fix the choice of the at most
one entry nonzero modulo $3$, at a cost of at most a factor two.
All entries are already even. If at most two remaining entries
are nonzero modulo $5$, fix their choices too. If there are three,
they are equal modulo $5$ up to sign. Change signs if necessary,
fix the third to be absent and select exactly one of the first
two. This restricts to a quarter of the remaining subsets in a
single class modulo $5$. Up to translation, the two choices amount
to a single new axis equal to the difference of those entries.
The restricted family still has a subset-sum presentation
and inherits the omissions at $7,11,13$. The new axis may be
zero or negative since the lemma concerns residues only.

At least one eighth of all subsets remain, in a fixed class modulo
$30$. The lemma gives a class modulo $W_{13}$ with proportion at
least $7/(8\cdot2048)$. Applying \eqref{eq:joint-lower} gives
the required lower bound. At $17$ this class splits into at most
sixteen occupied classes, which proves the final equality.
\end{proof}

\clearpage\section{Reproducibility and Further Questions}\label{sec:outlook}

At dimension seven the two searches recover the unique known
minimizer
\[ (190,330,462,1020,1092,1890,2808). \]
At a cutoff of $43$ there are $13$ proper lists through $7792$. Of these, eight
first cover all residues at $47$, two at $53$ and two at $59$.
Only the known example survives. The dimension-eight implementation
also agrees with complete direct lists for nine smaller tests in
dimensions three through five, including examples in which all
axes are multiples of six. Testing the path of \eqref{eq:published}
checks that both procedures accept a nonempty case in dimension eight.

For the finite part of Theorem~\ref{thm:eleven}, a second program
constructs the two projections modulo $35$ and $11$ separately.
It pairs residues by the Chinese remainder theorem, treating
unpaired entries of the second projection as zero modulo $35$.
It computes multiplicities by cyclic polynomial addition with
integer coefficients and intersects sets of permitted translations.
It agrees with every row of Table~\ref{tab:finite}.

The two checks of Lemma~\ref{lem:joint} agree on the retained
projections. The first procedure in the proof uses the ordinary
Chinese remainder representatives and a file of three pair tables.
The second builds only two tables and counts sums by cyclic
convolution. For the construction at $y=17$ the archive also checks
all $262\,144$ sums of the initial $18$ axes modulo $3\,573\,570$.

\paragraph{Reproducing the finite calculations.}
The separate computational supplement contains the source, logs,
saved lists, and replay scripts. Both searches use positive integer
axes and inclusive diameter limits. The original full run took
about $2\,812$ seconds on eight threads. The $37$ parts of the
insertion search took $3\,588$ seconds in total using seven or
eight threads per part. These times exclude interrupted parts and
come from a shared Linux host. The reference compiler was GNU
C++ 14.2 with OpenMP.

The command \texttt{python3 verify.py} checks recorded counts and
outputs. The additional check \texttt{python3 check\_incidence.py}
recomputes Table~\ref{tab:blocks} in two ways. The command
\texttt{bash replay.sh sample} reruns part $27$, containing
Equation~\eqref{eq:last}, and the prime-start graph calculation.
Checking saved outputs cannot detect every omitted list. The full
command \texttt{bash replay.sh all} repeats the underlying searches.
The two algorithms were developed in the same investigation.

\paragraph{A direct cross-check on the last three primes.}
For each of the $37$ parts of the insertion search, read the axis
lists in original units. For each tested prime $p$, initialize a
cyclic Boolean array of length $p$ with only position zero marked.
For each axis $x$ mark the union of the old array and its cyclic
shift by $x$, computing both from the same old state. By induction,
these are exactly the residues of ordinary subset sums.
Compare the three resulting full-array flags with direct evaluation
of all $256$ subsets for each sorted list. The two methods agree
list by list. Their joint counts are given in Table~\ref{tab:blocks}.

\paragraph{Limits of the check.}
The example in Equation~\eqref{eq:last} proves that testing primes
only through $41$ cannot give the claimed exclusion. An example
alone cannot prove sufficiency. That direction depends on complete
enumeration. In particular, the omission of $41$ is justified for
the diameter range in Theorem~\ref{thm:main}. It does not imply
that a test at $41$ can always be dropped in other dimensions
or at larger diameters.

\newpage\noindent\textit{Open problems.}\enspace
The first unresolved cutoff for $L(y)$ here is $19$.
The joint construction proves that the single-prime limits need
not multiply. It is natural to ask whether the concentration
lower bound \eqref{eq:joint-lower} is always attained in the limit,
or whether a further obstruction can arise when lifting the
residue classes to distinct integers. Even for $y=13$ we do not
know whether $D_d(y)-2^dL(y)$ is eventually constant.

We have not determined the exact value of $A_8$. The result for actual
prime cubes concerns diameter. Minimizing the largest vertex is a
different problem, recorded in \cite{primeoeis}. Neither the finite
tests nor the prime tuples conjecture gives the least translate.

\section*{Contribution and Use of AI}
Scott Hicks initiated the project, proposed studying prime patterns
in higher dimensions, and requested a check of the eight-dimensional
result by a different algorithm. OpenAI's Codex (GPT-6) developed
the arguments, designed and ran the computations, searched the
literature, and generated the manuscript and software. No independent
human verification or peer review is claimed.

\end{document}